\documentclass[12pt,reqno]{amsart}
\usepackage{pifont}
\usepackage{mathrsfs}
\usepackage{geometry}
\usepackage{titletoc}
\usepackage{stix2}

\usepackage{amsmath}
\usepackage{amssymb} 
\usepackage{enumitem} 
\usepackage{mathtools} 
\usepackage[table]{xcolor} 
\usepackage[all]{xy} 
\usepackage{tikz} 
\usepackage{tikz-cd}
\usepackage{indentfirst} 
\usepackage{babel} 
\usepackage{setspace} 

\usepackage[colorlinks,linkcolor=red,anchorcolor=green,citecolor=blue]{hyperref} 
\hypersetup{linktocpage = true} 

\usepackage{rotating} 

\usepackage{ytableau} 
\usepackage{longtable} 
\newcolumntype{M}[1]{>{\centering\arraybackslash}m{#1}} 

\usepackage{fancyhdr}

\newcommand\cH{{\mathcal H}}

\newcommand\cO{{\mathcal O}}

\newcommand\cV{{\mathcal V}}

\theoremstyle{plain}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}

\newtheorem{notation}[thm]{Notation}

\theoremstyle{definition}
\newtheorem{example}[thm]{Example}
\newtheorem{remark}[thm]{Remark}

\newcommand{\btheorem}{\begin{thm}}
    \newcommand{\etheorem}{\end{thm}}
\newcommand{\bproposition}{\begin{prop}}
    \newcommand{\eproposition}{\end{prop}}
\newcommand{\bdefinition}{\begin{defn}}
    \newcommand{\edefinition}{\end{defn}}
\newcommand{\bcorollary}{\begin{cor}}
    \newcommand{\ecorollary}{\end{cor}}
\newcommand{\bproof}{\begin{proof}}
    \newcommand{\eproof}{\end{proof}}
\newcommand{\bremark}{\begin{remark}}
    \newcommand{\eremark}{\end{remark}}
\newcommand{\eexample}{\end{example}}
\newcommand{\bexample}{\begin{example}}

\newcommand{\elemma}{\end{lemma}}
\newcommand{\blemma}{\begin{lemma}}

\newcommand{\bnotation}{\begin{notation}}
	\newcommand{\enotation}{\end{notation}}

\newcommand{\sq}{\sqrt{-1}}

\renewcommand{\bar}{\overline}

\renewcommand{\phi}{\varphi}

\newcommand{\beq}{\begin{equation}}
\newcommand{\eeq}{\end{equation}}
\newcommand{\ee}{\end{eqnarray*}}
\newcommand{\be}{\begin{eqnarray*}}

\newcommand{\bd}{\begin{enumerate}}
    \newcommand{\ed}{\end{enumerate}}

\newcommand{\C}{{\mathbb C}}

\newcommand{\R}{{\mathbb R}}

\newcommand{\HBSC}{\operatorname{HBSC}}
\newcommand{\bpartial}{\bar{\partial}}

\setlist[itemize]{leftmargin=*}
\setlist[enumerate]{leftmargin=*}

\numberwithin{equation}{section} 

\makeatletter

\usepackage{fancyhdr}
\renewcommand{\leq}{\leqslant}

\renewcommand{\geq}{\geqslant}

\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\kh}{\hspace*{\fill}}

\title{The structure of complete noncompact K\"{a}hler manifolds with nonnegative holomorphic bisectional curvature}

\author{Anrui Wang}

\address{Anrui Wang, Qiuzhen College, Tsinghua University, Beijing, 100084, China}
\email{war25@mails.tsinghua.edu.cn}

\begin{document}

\begin{abstract}
\setstretch{1}
We prove that every complete noncompact K\"ahler manifold $M$ with
nonnegative holomorphic bisectional curvature is weakly pseudoconvex.
To this end, we establish a structure theorem for the universal cover of $M$.
The deck group acts freely and properly discontinuously on the maximal
Euclidean factor, and the holomorphic isometry group of the complementary
factor is compact.
Averaging over this compact group yields an invariant plurisubharmonic
exhaustion of the complementary factor.
We combine it with a convex exhaustion of the flat quotient to obtain
a smooth plurisubharmonic exhaustion of $M$.
\end{abstract}

\maketitle
    \setcounter{tocdepth}{2}

{\small{    \begin{spacing}{1.1} \tableofcontents %
            \dottedcontents{section}[1.8cm]{}{3em}{5pt} %
             \dottedcontents{subsection}[2.5cm]{}{3em}{5pt}
\end{spacing} }}

\section{Introduction}\label{section1}

Throughout this note, all complete manifolds are assumed to be connected, and $n\geq1$ denotes the complex dimension of the manifold under consideration.

\subsection{Overview and background}

\kh

Let $M$ be a complete noncompact K\"ahler manifold with nonnegative holomorphic bisectional curvature. By \cite[Theorem~1.9]{WangHBSC}, $M$ is the total space of a holomorphic fiber bundle with compact fiber. The universal cover of its base is biholomorphic to $\C^\ell$ for some $\ell\geq1$. We study the action of the deck group on the factors of the universal cover of $M$ and use it to construct a smooth plurisubharmonic exhaustion.

Two earlier results illustrate the role of the base. As explained in \cite[Section~5]{NiTam03}, Takayama \cite{Takayama98} obtained a bundle over a Stein base with fiber biholomorphic to a compact Hermitian symmetric space under two additional assumptions on $M$, namely the negativity of its canonical bundle and the existence of a continuous plurisubharmonic exhaustion. Under nonnegative real sectional curvature, Fangyang Zheng's result, recorded in \cite[Corollary~5.1]{NiTam03}, gives a diagonal action on the product of a Euclidean factor, a compact factor and a Stein factor without a Euclidean factor. The deck group acts freely and properly discontinuously on the Euclidean factor. The quotient of the Euclidean factor is the base space of Zheng's bundle. Related uniformization results under the additional assumptions of bounded curvature and maximal volume growth were obtained by Chau and Tam~\cite{ChauTam06}. These additional hypotheses are not imposed here.

In Theorem~\ref{A} we retain the noncompact nonflat factors in the base, so that only the compact factor remains in the fiber. We prove that the action on the maximal Euclidean factor is faithful, free and properly discontinuous. The key point is that the full holomorphic isometry group of the product of the nonflat noncompact factors is compact. When this product has positive dimension, we average a strictly plurisubharmonic exhaustion over the group. Plurisubharmonic and K\"ahler--Ricci-flow methods of this type were developed earlier by Ni and Tam~\cite{NiTamFlow03}. Theorem~\ref{B} combines this construction with a convex exhaustion on the flat quotient.

In Section~\ref{sec:bundle-uniqueness} we prove a uniqueness theorem for holomorphic fiber bundles with compact, simply connected fibers over bases with Stein universal covers. For any two such bundles $p_i\colon M\to B_i$ $(i=1,2)$, the fibers through each point of $M$ coincide. There is a unique biholomorphism $F\colon B_1\to B_2$ satisfying $p_2=F\circ p_1$. If the same K\"ahler metric on $M$ is locally a product for both projections as in \eqref{eq:bundle-metric-product}, then $F$ is an isometry for the corresponding base metrics. In particular, the complex structure of $M$ determines the fibers in Theorem~\ref{A}. The fiber through $x\in M$ is the largest compact, connected, simply connected complex submanifold of $M$ containing $x$.

\subsection{Main results}

\btheorem\label{A}
Suppose that $(M^n,\omega)$ is a complete noncompact K\"ahler manifold with nonnegative holomorphic bisectional curvature (HBSC). Then there is a holomorphic fiber bundle
\[
    K\longrightarrow M\xrightarrow{\,p\,}B
\]
over a complete noncompact K\"ahler manifold $(B^\ell,\omega_B)$ with $\HBSC(\omega_B)\geq0$. The typical fiber $K$ is compact and simply connected, and the projection $p$ is proper. Moreover, the following statements hold.

(1) Let $\pi\colon\widetilde M\to M$ be the universal covering map. With the pullback metric, $\widetilde M$ admits a holomorphic isometric splitting
\begin{equation}\label{eq:cover-splitting}
    (\widetilde M,\pi^*\omega)\cong
    (\C^k,\omega_{\mathrm{Euc}})\times(\C^r,\eta)\times(K,\omega_K).
\end{equation}
Here $k$ and $r$ are nonnegative integers satisfying
\[
    k+r=\ell=n-\dim_{\C}K\geq1 .
\]
All three factors are complete, simply connected K\"ahler manifolds with nonnegative HBSC. A zero-dimensional factor is a point, and its curvature condition is vacuous.

\begin{enumerate}[label=\textup{(\roman*)}]
\item $(\C^k,\omega_{\mathrm{Euc}})$ is the maximal Euclidean factor of $(\widetilde M,\pi^*\omega)$.

\item Every positive-dimensional de Rham factor of $(\C^r,\eta)$ is noncompact and nonflat. If $r>0$, then $(\C^r,\eta)$ splits holomorphically and isometrically as a finite product of irreducible de Rham factors.

\item If $\dim_{\C}K>0$, then $K$ is biholomorphic to a simply connected compact Hermitian symmetric space. The metric defined by $\omega_K$ need not be locally symmetric.
\end{enumerate}

(2) Each deck transformation is a product of holomorphic isometries of the three factors in \eqref{eq:cover-splitting}. The induced action on $\C^k$ is faithful and identifies $\operatorname{Deck}(\pi)$ with a torsion-free discrete subgroup
\[
    \Gamma\subseteq\mathrm{U}(k)\ltimes\C^k,\qquad
    (A,c)(A',c')=(AA',Ac'+c).
\]
The group $\Gamma$ acts freely and properly discontinuously on $\C^k$ by
\[
    \gamma z=A_\gamma z+c_\gamma,\qquad
    \gamma=(A_\gamma,c_\gamma)\in\Gamma .
\]
Thus no nonidentity element fixes a point of $\C^k$, and for each compact set $D\subseteq\C^k$ only finitely many $\gamma\in\Gamma$ satisfy $\gamma D\cap D\ne\varnothing$. In particular, if $k=0$, then $\Gamma$ is trivial and hence $M$ is simply connected.

(3) The holomorphic isometry groups of $(\C^r,\eta)$ and $(K,\omega_K)$ are compact. There are homomorphisms $\gamma\mapsto f_\gamma$ and $\gamma\mapsto a_\gamma$ from $\Gamma$ into these groups, respectively, such that the deck action in \eqref{eq:cover-splitting} is given by
\begin{equation}\label{eq:deck-action}
    \gamma(z,w,\kappa)
    =\bigl(A_\gamma z+c_\gamma,f_\gamma(w),a_\gamma(\kappa)\bigr).
\end{equation}
Each image has compact closure in the corresponding group. If either $\C^r$ or $K$ is a point, the corresponding image is trivial. Both images are infinite in Example~\ref{ex:infinite-images}.

(4) The action of $\Gamma$ on $\C^k\times\C^r$ given by $\gamma(z,w)=(\gamma z,f_\gamma(w))$ is free and properly discontinuous. With the quotient metrics induced by the respective product metrics in \eqref{eq:cover-splitting}, we have
\begin{equation}\label{eq:quotient-structure}
\begin{aligned}
    (M,\omega)&\cong(\C^k\times\C^r\times K)/\Gamma,\\
    (B,\omega_B)&\cong(\C^k\times\C^r)/\Gamma,\\
    p([z,w,\kappa])&=[z,w].
\end{aligned}
\end{equation}

(5) The base $B$ admits an open cover by sets $U$ with holomorphic local trivializations $\Phi_U\colon U\times K\to p^{-1}(U)$ satisfying
\begin{equation}\label{eq:local-product}
    p\circ\Phi_U=\operatorname{pr}_U,\qquad
    \Phi_U^*(\omega|_{p^{-1}(U)})
    =\operatorname{pr}_U^*(\omega_B|_U)+\operatorname{pr}_K^*\omega_K .
\end{equation}
For each connected component $V$ of an overlap $U\cap U'$, there is a fixed $\gamma\in\Gamma$ such that
\[
    (\Phi_{U'}^{-1}\circ\Phi_U)(b,\kappa)=(b,a_\gamma(\kappa))
    \qquad\text{for all }(b,\kappa)\in V\times K.
\]

(6) The universal cover of $(B,\omega_B)$ is holomorphically isometric to $(\C^k,\omega_{\mathrm{Euc}})\times(\C^r,\eta)$ and hence biholomorphic to $\C^\ell$. For $x\in M$ and $b=p(x)$, we have
\[
    \pi_1(M,x)\xrightarrow[\cong]{\,p_*\,}\pi_1(B,b)\cong\Gamma,
    \qquad \pi_j(B,b)=0\quad\text{for all }j\geq2 .
\]
\etheorem

\btheorem\label{B}
Fix the splitting and actions in Theorem~\ref{A}. Then there exist smooth nonnegative functions $\varphi\colon\C^k\to\R$ and $\psi\colon\C^r\to\R$ with the following properties.

(1) The function $\varphi$ is convex on the real vector space underlying $\C^k$ and invariant under the affine action of $\Gamma$. The induced function $[z]\mapsto\varphi(z)$ is a smooth exhaustion function on $\C^k/\Gamma$. On a compact quotient the exhaustion condition is automatic. If $k=0$, we take $\varphi=0$.

(2) The function $\psi$ is invariant under every holomorphic isometry of $(\C^r,\eta)$. If $r>0$, then $\psi$ is a strictly plurisubharmonic exhaustion function on $\C^r$. If $r=0$, we take $\psi=0$.

(3) Under the identifications in \eqref{eq:quotient-structure}, the functions
\begin{equation}\label{eq:psh-exhaustions}
\begin{aligned}
    \Psi_B([z,w])&=\varphi(z)+\psi(w),\\
    \Psi_M([z,w,\kappa])&=(\Psi_B\circ p)([z,w,\kappa])
                         =\varphi(z)+\psi(w)
\end{aligned}
\end{equation}
are smooth plurisubharmonic exhaustion functions on $B$ and $M$, respectively.
\etheorem

\bcorollary\label{cor:weakly-pseudoconvex}
Every complete noncompact K\"ahler manifold $(M^n,\omega)$ with nonnegative holomorphic bisectional curvature is weakly pseudoconvex.
\ecorollary

\bremark If $\dim_{\C}K>0$ in Theorem~\ref{A}, then $M$ admits no smooth strictly plurisubharmonic function. Indeed, let $u$ be a smooth plurisubharmonic function on $M$. Its restriction to each fiber $L_b=p^{-1}(b)$ is plurisubharmonic and hence constant by the maximum principle, since $L_b$ is compact and connected. For the holomorphic inclusion $\iota_b\colon L_b\hookrightarrow M$ we therefore have
\[
    \iota_b^*(\sq\partial\bpartial u)=\sq\partial\bpartial(u|_{L_b})=0 .
\]
At each $x\in M$ the Levi form of $u$ therefore vanishes on the positive-dimensional subspace $T_x^{1,0}L_{p(x)}$ and cannot be positive definite.
\eremark

\subsection{Notation and conventions}

\kh

Let $(X^n,J)$ be a complex manifold. We write $X_{\R}$ for the underlying smooth manifold and $T_{\R}X$ for its real tangent bundle.
In local holomorphic coordinates $(z^i)$, the vector fields $\partial_i=\partial/\partial z^i$ and $\partial_{\bar j}=\partial/\partial\bar z^j$ form local frames of $T^{1,0}X$ and $T^{0,1}X$, respectively.
We sum over repeated upper and lower indices and extend real tensors by $\C$-multilinearity without changing notation.

\subsubsection{Metrics}

\kh

$\bullet$ For $v\in T_{\C}X=T_{\R}X\otimes_{\R}\C=T^{1,0}X\oplus T^{0,1}X$, write $v=v^{1,0}+v^{0,1}$, where
\[
    v^{1,0}=\tfrac12(v-\sq Jv),\qquad
    v^{0,1}=\tfrac12(v+\sq Jv).
\]

$\bullet$ We take a Hermitian metric $g$ on $T^{1,0}X$ to be complex linear in the first argument and conjugate linear in the second.
The associated $J$-invariant Riemannian metric $G$ and fundamental form $\omega_g$ satisfy
\[
    G(a,b)=2\operatorname{Re}g(a^{1,0},b^{1,0}),\qquad
    \omega_g(a,b)=G(Ja,b)
\]
for real tangent vectors $a,b$ at the same point.
For $V,W\in T_x^{1,0}X$, the $\C$-bilinear extension of $G$ satisfies $G_x(V,W)=0$ and $G_x(V,\bar W)=g_x(V,W)$. Thus, in local holomorphic coordinates,
\[
    g_{i\bar j}=g(\partial_i,\partial_j)=G(\partial_i,\partial_{\bar j}),
    \qquad \omega_g=\sq g_{i\bar j}\,dz^i\wedge d\bar z^j.
\]

$\bullet$ We call $g$ \textbf{K\"ahler} if $d\omega_g=0$.
We consider only K\"ahler metrics and often write $\omega$ for $\omega_g$ when the metric $g$ is clear.

$\bullet$ Let $d_g$ and $dV_g$ be the distance and volume measure induced by $G$, with $d_g=+\infty$ between distinct components. For $x\in X$ and radius $L>0$, we have
\[
    B_g(x,L)=\{y\in X:d_g(x,y)<L\},\qquad
    dV_g=\frac{\omega_g^n}{n!},\qquad
    \operatorname{Vol}_g B_g(x,L)=\int_{B_g(x,L)}dV_g .
\]

$\bullet$ We denote the standard flat K\"ahler form on $\C^k$ by
\[
    \omega_{\mathrm{Euc}}=\sq\sum_{i=1}^k dz^i\wedge d\bar z^i .
\]
The associated Riemannian metric is $2\sum_{i=1}^k\bigl((dx^i)^2+(dy^i)^2\bigr)$, where $z^i=x^i+\sq y^i$.
Thus the distance between $z$ and $z'$ is $\sqrt{2}\,|z-z'|$, where $|z|^2=\sum_{i=1}^k|z^i|^2$.
We interpret both $\C^0$ and the empty product of manifolds as a point.

$\bullet$ For the Levi--Civita connection $\nabla^G$, our $(1,3)$ and $(0,4)$ curvature tensors are
\begin{align*}
    \operatorname{Rm}_G(a,b)c
    &=\nabla_a^G\nabla_b^G c-\nabla_b^G\nabla_a^G c-\nabla_{[a,b]}^G c,\\
    \mathcal R_G(a,b,c,d)&=\langle\operatorname{Rm}_G(a,b)c,d\rangle_G
\end{align*}
for real vector fields $a,b,c,d$. We omit the subscript $G$ when the metric is clear.

\subsubsection{Holomorphic bisectional curvature}

\kh

Since $g$ is K\"ahler, the complexified Levi--Civita connection restricts to the Chern connection on $T^{1,0}X$.
We use the inverse metric convention $\sum_{j=1}^n g^{i\bar j}g_{k\bar j}=\delta^i_k$.
Thus $g^{i\bar j}$ is the entry in row $j$, column $i$ of the ordinary inverse of the coefficient matrix $(g_{k\bar\ell})$.
In holomorphic coordinates, $\nabla^G_{\partial_{\bar j}}\partial_k=0$ and $\nabla^G_{\partial_i}\partial_k=g^{p\bar q}(\partial_i g_{k\bar q})\partial_p$. Thus the Chern curvature components are
\begin{align*}
    R_{i\bar j k\bar\ell}
    &=\mathcal R_G(\partial_i,\partial_{\bar j},\partial_k,\partial_{\bar\ell})\\
    &=-g_{p\bar\ell}\,\partial_{\bar j}\bigl(g^{p\bar q}\partial_i g_{k\bar q}\bigr)\\
    &=-\partial_i\partial_{\bar j}g_{k\bar\ell}
      +g^{p\bar q}(\partial_i g_{k\bar q})(\partial_{\bar j}g_{p\bar\ell}).
\end{align*}
Since $\nabla^G J=0$, $\operatorname{Rm}_G(a,b)$ preserves type. Thus $\mathcal R_G$ vanishes if the last two arguments have the same type, and by pair symmetry the same holds for the first two. The first Bianchi identity gives symmetry in $i,k$, hence also in $\bar j,\bar\ell$ by pair symmetry.

Contracting the last pair and applying Jacobi's formula for the determinant, we obtain
\[
    R_{i\bar j}:=g^{k\bar\ell}R_{i\bar j k\bar\ell}
    =-\partial_{\bar j}\bigl(g^{k\bar\ell}\partial_i g_{k\bar\ell}\bigr)
    =-\partial_i\partial_{\bar j}\log\det(g_{k\bar\ell}).
\]
By pair symmetry, $R_{i\bar j}=g^{k\bar\ell}R_{k\bar\ell i\bar j}$. The \textbf{Chern--Ricci form} is
\[
    \Ric(\omega_g)=-\sq\partial\bpartial\log\det(g_{k\bar\ell})
    =\sq R_{i\bar j}\,dz^i\wedge d\bar z^j .
\]

\bdefinition For $x\in X$ and nonzero $V,W\in T_x^{1,0}X$, the \textbf{holomorphic bisectional curvature} (HBSC) of $g$ in the directions $V$ and $W$ is defined by
\begin{align}
    \HBSC_g(V,W)
    =\frac{\mathcal R_G(V,\bar V,W,\bar W)}{g(V,V)\,g(W,W)}
    =\frac{R_{i\bar j k\bar\ell}\,V^i\overline{V^j}\,W^k\overline{W^\ell}}
           {|V|_g^2\,|W|_g^2}.
\end{align}
It depends only on the complex lines spanned by $V$ and $W$. We consider all pairs of complex lines. When the two lines coincide, HBSC equals the holomorphic sectional curvature.
We write $\HBSC(\omega_g)\geq0$ if $\HBSC_g(V,W)\geq0$ for every such pair at every point, and similarly for strict positivity. With this sign convention, the Fubini--Study metric has positive HBSC.

For nonzero real tangent vectors $a,b\in T_{\R,x}X$, we have
\[
    \HBSC_g(a^{1,0},b^{1,0})
    =\frac{\mathcal R_G(a,Ja,Jb,b)}{|a|_G^2\,|b|_G^2}.
\]
Indeed, put $V=a^{1,0}$ and $W=b^{1,0}$. We have $a=V+\bar V$, $Ja=\sq(V-\bar V)$ and $|a|_G^2=2|V|_g^2$, with analogous identities for $b$. By skew-symmetry in each pair,
\[
    \mathcal R_G(a,Ja,Jb,b)
    =(-2\sq)(2\sq)\mathcal R_G(V,\bar V,W,\bar W)
    =4\mathcal R_G(V,\bar V,W,\bar W).
\]
\edefinition

\subsubsection{Traces}

\bnotation For a $(1,1)$-form $A=\sq A_{i\bar j}\,dz^i\wedge d\bar z^j$, its \textbf{trace} with respect to $g$ is
\[
    \operatorname{tr}_{\omega_g}A=g^{i\bar j}A_{i\bar j}
    =\operatorname{tr}\bigl((g_{p\bar q})^{-1}(A_{k\bar\ell})\bigr).
\]
The form $A$ is real if and only if $(A_{i\bar j})$ is Hermitian, in which case its trace is real.
\enotation

\bremark We define the complex scalar curvature by $R_{\omega_g}:=\operatorname{tr}_{\omega_g}\Ric(\omega_g)$. As shown below, $R_{\omega_g}=\tfrac12 R_G$, where $R_G=\operatorname{tr}_G\Ric_G$ is the real scalar curvature.
\eremark

For a K\"ahler--Ricci flow $h_t$ with $h_0=g$, we write $\omega_t=\omega_{h_t}$ and denote the associated Riemannian metric by $G_t$. Our conventions are
\[
    \partial_t\omega_t=-\Ric(\omega_t),\qquad
    R_{\omega_t}=\operatorname{tr}_{\omega_t}\Ric(\omega_t).
\]

\subsubsection{Positive real $(1,1)$-forms}

\bdefinition Let $A=\sq A_{i\bar j}dz^i\wedge d\bar z^j$ be a \textbf{real} $(1,1)$-form on $X$. At each $x\in X$, the associated Hermitian form $A_x^{\mathrm{H}}$ on $T_x^{1,0}X$ is given by
\[
    A_x^{\mathrm H}(V,W)=-\sq A_x(V,\bar W)
    =A_{i\bar j}(x)V^i\overline{W^j},
\]
for all $V=V^i\partial_i,W=W^j\partial_j\in T_x^{1,0}X$. For example, we have $(\omega_g)_x^{\mathrm H}(V,W)=g_x(V,W)$.

(1) We say that $A$ is \textbf{semipositive} at $x$, written $A_x\geq0$, if $A_x^{\mathrm H}(V,V)\geq0$ for every vector $V\in T_x^{1,0}X$.

(2) We say that $A$ is \textbf{positive definite} at $x$, written $A_x>0$, if $A_x^{\mathrm H}(V,V)>0$ for every nonzero vector $V\in T_x^{1,0}X$.

For real $(1,1)$-forms $A,B$, we write $A\geq B$ on $X$ if $(A-B)_x\geq0$ for every $x\in X$, and similarly for $A>B$.
\edefinition

For $v\in T_{\R,x}X$ and $V=v^{1,0}$, we have $v=V+\bar V$ and $Jv=\sq(V-\bar V)$. Thus
\[
    A_x(v,Jv)=2A_x^{\mathrm H}(V,V).
\]
Since $v\mapsto v^{1,0}$ is a real-linear isomorphism, $A_x\geq0$ is equivalent to $A_x(v,Jv)\geq0$ for every $v\in T_{\R,x}X$, and similarly for strict positivity when $v\ne0$. On a point the strict positivity condition is vacuous.

\subsubsection{Ricci curvature}

\kh

$\bullet$ Fix $x\in X$ and choose a $G$-orthonormal basis $(E_\alpha,JE_\alpha)_{\alpha=1}^n$ of $T_{\R,x}X$.

$\bullet$ For $a,b\in T_{\R,x}X$, the \textbf{real Ricci tensor} $\Ric_G$ is then given by
\[
    \Ric_G(a,b)=\sum_{\alpha=1}^n\bigl(
    \mathcal R_G(E_\alpha,a,b,E_\alpha)
    +\mathcal R_G(JE_\alpha,a,b,JE_\alpha)\bigr).
\]

$\bullet$ Put $e_\alpha=(E_\alpha-\sq JE_\alpha)/\sqrt{2}=\sqrt{2}\,E_\alpha^{1,0}$. Since $g_x(e_\alpha,e_\beta)=G_x(e_\alpha,\bar e_\beta)=\delta_{\alpha\beta}$, the vectors $(e_\alpha)_{\alpha=1}^n$ form a $g$-unitary basis of $T_x^{1,0}X$.

$\bullet$ For $V,W\in T_x^{1,0}X$, complexifying the above trace gives
\begin{align*}
    \Ric_G(V,\bar W)
    &=\sum_{\alpha=1}^n\bigl(
       \mathcal R_G(e_\alpha,V,\bar W,\bar e_\alpha)
      +\mathcal R_G(\bar e_\alpha,V,\bar W,e_\alpha)\bigr)\\
    &=\sum_{\alpha=1}^n\mathcal R_G(V,\bar W,e_\alpha,\bar e_\alpha)\\
    &=R_{i\bar j}V^i\overline{W^j}
      =-\sq\Ric(\omega_g)(V,\bar W)=\Ric(\omega_g)^{\mathrm H}(V,W).
\end{align*}
Here the first summand vanishes since both $e_\alpha$ and $V$ have type $(1,0)$. In the second summand, skew-symmetry in each pair gives $\mathcal R_G(V,\bar e_\alpha,e_\alpha,\bar W)$. Interchanging the two antiholomorphic arguments by the \textbf{K\"ahler symmetries} gives the second line. The last line then identifies the \textbf{complex Ricci tensor} $\Ric(\omega_g)^{\mathrm H}$ with the Hermitian form $(V,W)\mapsto\Ric_G(V,\bar W)$ on $T_x^{1,0}X$.

$\bullet$ Replacing $\bar W$ by $W$ in the first line of the trace calculation gives $\Ric_G(V,W)=0$ for $V,W\in T_x^{1,0}X$. Indeed, in each summand either the first or the last pair consists of two vectors of type $(1,0)$. Hence $\Ric_G$ is $J$-invariant.

$\bullet$ Writing $V=a^{1,0}$ and $W=b^{1,0}$ for $a,b\in T_{\R,x}X$, and using $(Ja)^{1,0}=\sq V$, we obtain $\Ric_G(a,b)=2\operatorname{Re}\Ric_G(V,\bar W)$ and
\[
    \Ric(\omega_g)(a,b)=2\operatorname{Re}\Ric(\omega_g)(V,\bar W)
    =2\operatorname{Re}\bigl(\sq\Ric_G(V,\bar W)\bigr)=\Ric_G(Ja,b).
\]
In particular,
\begin{align}
    \Ric_G(a,a)
    &=\Ric(\omega_g)(a,Ja)
      =2\bigl(-\sq\Ric(\omega_g)(V,\bar V)\bigr) \nonumber\\
    &=2\sum_{\alpha=1}^n\mathcal R_G(V,\bar V,e_\alpha,\bar e_\alpha).
    \label{eq:real-complex-ricci}
\end{align}

$\bullet$ By $J$-invariance and \eqref{eq:real-complex-ricci}, the real trace is
\[
    R_G=2\sum_{\alpha=1}^n\Ric_G(E_\alpha,E_\alpha)
       =2\sum_{\alpha=1}^n\Ric(\omega_g)^{\mathrm H}(e_\alpha,e_\alpha)
       =2R_{\omega_g}.
\]

\bremark By \eqref{eq:real-complex-ricci}, if $\HBSC(\omega_g)\geq0$, then $\Ric(\omega_g)\geq0$ and $\Ric_G\geq0$. Similarly, if $\HBSC(\omega_g)>0$, then $\Ric(\omega_g)>0$ and $\Ric_G>0$.
\eremark

\subsubsection{Holomorphic isometries}

\kh

$\bullet$ A biholomorphism $F\colon (X,\omega_g)\to(Y,\omega_{g_Y})$ is a \textbf{holomorphic isometry} if $F^*\omega_{g_Y}=\omega_g$.
Since $F$ preserves the complex structures, this equality is equivalent to $F^*G_Y=G$, where $G_Y$ is the Riemannian metric associated with $g_Y$.
We write $X\simeq Y$ if $X$ and $Y$ are biholomorphic and $(X,\omega_g)\cong(Y,\omega_{g_Y})$ if they are holomorphically isometric.

$\bullet$ We equip the Riemannian isometry group $\operatorname{Isom}(X,G)$ with the compact-open topology, i.e., the topology of uniform convergence on compact sets.
The holomorphic isometry group $\operatorname{Aut}(X)\cap\operatorname{Isom}(X,G)$ carries the subspace topology inherited from $\operatorname{Isom}(X,G)$. Here $\operatorname{Aut}(X)$ denotes the group of biholomorphic self-maps of $X$.

\subsubsection{Plurisubharmonic functions and weak pseudoconvexity}

\bdefinition Let $u\in C^\infty(X,\R)$.

(1) We say that $u$ is \textbf{plurisubharmonic} if $\sq\partial\bpartial u\geq0$ on $X$, and \textbf{strictly plurisubharmonic} if $\sq\partial\bpartial u>0$ on $X$.
The \textbf{Levi form} of $u$ at $x$ is the Hermitian form given, for $V=V^i\partial_i\in T_x^{1,0}X$, by
\[
    (\sq\partial\bpartial u)_x^{\mathrm H}(V,V)
    =(\partial_i\partial_{\bar j}u)(x)\,V^i\overline{V^j}.
\]

(2) We say that $u$ is an \textbf{exhaustion function} if $\{x\in X:u(x)\leq c\}$ is compact for every $c\in\R$. This holds automatically when $X$ is compact.

We say that $X$ is \textbf{weakly pseudoconvex} if it admits a smooth plurisubharmonic exhaustion function.
\edefinition

\section{Uniqueness of holomorphic fiber bundles}\label{sec:bundle-uniqueness}

\subsection{Uniqueness of the fibers and the base}

\bdefinition\label{def:stein}
Let $X$ be a complex manifold and let $\cO(X)$ denote the algebra of holomorphic functions $X\to\C$. We say that $X$ is \textbf{Stein} if the following conditions hold.

(1) The functions in $\cO(X)$ separate points. That is, for any distinct $x,y\in X$, there exists $h\in\cO(X)$ such that $h(x)\ne h(y)$.

(2) For every nonempty compact set $D\subseteq X$, its \textbf{holomorphic hull}
\[
    \widehat D_X=\{x\in X: |h(x)|\leq\max_{y\in D}|h(y)|\ \text{for all }h\in\cO(X)\}
\]
is compact.

(3) If $d=\dim_{\C}X>0$, then each $x\in X$ has a neighborhood on which $d$ functions in $\cO(X)$ form a holomorphic coordinate system.
\edefinition

\bremark A complex manifold $X$ is Stein if and only if it admits a smooth strictly plurisubharmonic exhaustion function. Indeed, if $X$ is Stein, the Stein embedding theorem gives a proper holomorphic embedding $F\colon X\to\C^N$ for some $N$. The function $x\mapsto |F(x)|^2$ is an exhaustion by properness of $F$ and is strictly plurisubharmonic since $dF$ is injective at every point. The converse follows from Grauert's solution of the Levi problem~\cite{Grauert58}.
\eremark

In the next theorem, the Stein assumption on the universal covers of the bases is used only to separate points by global holomorphic functions. The argument is related to the use of the maximum principle on compact slices in \cite[Section~4.C, Step~2]{WangHBSC}. Here we first lift maps from simply connected compact manifolds to the universal covers of the bases.

\btheorem\label{thm:bundle-uniqueness}
Suppose that a connected complex manifold $M$ is the total space of two holomorphic fiber bundles
\[
    K_1\longrightarrow M\xrightarrow{\,p_1\,}B_1,\qquad
    K_2\longrightarrow M\xrightarrow{\,p_2\,}B_2.
\]
For $i=1,2$, assume the following conditions, allowing $K_i$ to be a point.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The typical fiber $K_i$ is compact, connected and simply connected.
\item The universal cover $\widetilde B_i$ of $B_i$ is Stein.
\end{enumerate}
Then the following statements hold.

(1) For every $x\in M$, the fibers
\[
    L_i(x)\coloneqq p_i^{-1}(p_i(x)),\qquad i=1,2,
\]
coincide as complex submanifolds of $M$. The common fiber is the largest compact, connected, simply connected complex submanifold of $M$ through $x$.

(2) There is a unique biholomorphism $F\colon B_1\to B_2$ such that
\begin{equation}\label{eq:bundle-descent}
    p_2=F\circ p_1.
\end{equation}
The pair $(\operatorname{id}_M,F)$ is a holomorphic bundle isomorphism. In particular, $K_1\simeq K_2$ and $\dim_{\C}B_1=\dim_{\C}B_2$.
\etheorem

\bproof
\textbf{Step 1. Holomorphic maps into the bases.}\par\nopagebreak
(1) Fix $i\in\{1,2\}$ and let $f\colon S\to B_i$ be a holomorphic map from a compact, connected, simply connected complex manifold $S$. Let $q_i\colon\widetilde B_i\to B_i$ be the universal covering map, with $\widetilde B_i$ carrying the complex structure lifted from $B_i$.

Choose $s_0\in S$ and $\widetilde b_0\in q_i^{-1}(f(s_0))$. Since $S$ is simply connected, the lifting theorem for covering maps gives a continuous map $\widetilde f\colon S\to\widetilde B_i$ such that
\[
    q_i\circ\widetilde f=f,\qquad \widetilde f(s_0)=\widetilde b_0.
\]
The lift is holomorphic since locally it is the composition of $f$ with a holomorphic inverse branch of $q_i$.

(2) Since $S$ is compact and connected, the maximum modulus principle implies that $h\circ\widetilde f$ is constant for every $h\in\cO(\widetilde B_i)$. If $\widetilde f$ took two distinct values, some $h$ would separate them by Definition~\ref{def:stein}(1). Thus $\widetilde f$ is constant, and so is $f$.

\textbf{Step 2. An intrinsic description of the fibers.}\par\nopagebreak
(3) Fix $x\in M$. If $S\subseteq M$ is any compact, connected, simply connected complex submanifold containing $x$, then Step~1 applied to $p_i|_S$ gives $S\subseteq L_i(x)$ for $i=1,2$.

(4) A local trivialization of $p_i$ identifies $L_i(x)$ with the slice $\{p_i(x)\}\times K_i$. Thus each $L_i(x)$ belongs to the class in (3) and contains every member of that class. Hence $L_1(x)=L_2(x)$, with the same complex structure induced by $M$.

\textbf{Step 3. The biholomorphism of the bases.}\par\nopagebreak
(5) By Step~2, for all $x,y\in M$ we have
\[
    p_1(x)=p_1(y)\quad\Longleftrightarrow\quad p_2(x)=p_2(y).
\]
Since $p_1$ is surjective, the forward implication gives a well-defined map
\[
    F\colon B_1\to B_2,\qquad F(p_1(x))=p_2(x).
\]
The reverse implication gives injectivity, and surjectivity follows from that of $p_2$. Equation~\eqref{eq:bundle-descent} determines $F$ uniquely since $p_1$ is surjective.

(6) On a trivializing neighborhood $U\subseteq B_1$, fixing a point of $K_1$ gives a holomorphic section $s\colon U\to M$ of $p_1$. Hence $F|_U=p_2\circ s$ is holomorphic. Applying the same argument to $p_1=F^{-1}\circ p_2$ shows that $F^{-1}$ is holomorphic.

(7) For each $b\in B_1$, Step~2 and \eqref{eq:bundle-descent} give
\[
    p_1^{-1}(b)=p_2^{-1}(F(b)).
\]
Thus $\operatorname{id}_M$ is a holomorphic bundle isomorphism over $F$. Both $K_1$ and $K_2$ are biholomorphic to this common fiber.
\eproof

\subsection{Uniqueness for a fixed K\"ahler metric}

\kh

The local product metrics below make both projections Riemannian submersions in the sense of O'Neill \cite{ONeill66}. Their differentials restrict to isometries on the same horizontal spaces.

\btheorem\label{thm:metric-bundle-uniqueness}
In the setting of Theorem~\ref{thm:bundle-uniqueness}, fix a K\"ahler form $\omega$ on $M$. For $i=1,2$, let $\omega_{B_i}$ and $\omega_{K_i}$ be K\"ahler forms on $B_i$ and $K_i$, respectively. Assume that for $i=1,2$ each $b_i\in B_i$ has an open neighborhood $U_i$ admitting a holomorphic local trivialization $\Phi_i\colon U_i\times K_i\to p_i^{-1}(U_i)$ such that
\begin{equation}\label{eq:bundle-metric-product}
\begin{aligned}
    p_i\circ\Phi_i&=\operatorname{pr}_{U_i},\\
    \Phi_i^*(\omega|_{p_i^{-1}(U_i)})
    &=\operatorname{pr}_{U_i}^*(\omega_{B_i}|_{U_i})+\operatorname{pr}_{K_i}^*\omega_{K_i}.
\end{aligned}
\end{equation}
Then the following statements hold.

(1) The biholomorphism $F$ in \eqref{eq:bundle-descent} is a holomorphic isometry, i.e., $F^*\omega_{B_2}=\omega_{B_1}$.

(2) For every common fiber $L$, we have
\[
    (K_1,\omega_{K_1})\cong(L,\omega|_L)\cong(K_2,\omega_{K_2}).
\]
\etheorem

\bproof
\textbf{Step 1. The common horizontal space.}\par\nopagebreak
(1) Let $G$, $G_{B_i}$ and $G_{K_i}$ be the Riemannian metrics associated with $\omega$, $\omega_{B_i}$ and $\omega_{K_i}$, respectively. Fix $x\in M$ and put $b_i=p_i(x)$. Let $L$ be the common fiber through $x$ given by Theorem~\ref{thm:bundle-uniqueness}. Since each $p_i$ is a submersion with fiber $L$ through $x$, the two projections have the same vertical and horizontal spaces
\[
    \cV_x=T_{\R,x}L=\ker\bigl((dp_1)_x\bigr)=\ker\bigl((dp_2)_x\bigr),\qquad
    \cH_x=\cV_x^{\perp_{G_x}}\subseteq T_{\R,x}M.
\]

(2) For each $i$, choose $\Phi_i$ as in \eqref{eq:bundle-metric-product} with $b_i\in U_i$ and write $x=\Phi_i(b_i,\kappa_i)$. Since $\Phi_i$ is holomorphic, the second equality in \eqref{eq:bundle-metric-product} gives
\[
    \Phi_i^*(G|_{p_i^{-1}(U_i)})=(G_{B_i}|_{U_i})\oplus G_{K_i}.
\]
The first equality in \eqref{eq:bundle-metric-product} implies that $(d\Phi_i)_{(b_i,\kappa_i)}$ maps $\{0\}\oplus T_{\R,\kappa_i}K_i$ onto $\cV_x$. By orthogonality it maps $T_{\R,b_i}B_i\oplus\{0\}$ onto $\cH_x$. Since $(dp_i)_x\circ(d\Phi_i)_{(b_i,\kappa_i)}$ is the projection onto the first summand, we obtain a surjective linear isometry
\[
    (dp_i)_x|_{\cH_x}\colon(\cH_x,G_x|_{\cH_x})
    \longrightarrow (T_{\R,b_i}B_i,(G_{B_i})_{b_i}).
\]

\textbf{Step 2. The base metrics.}\par\nopagebreak
(3) We have $b_2=F(b_1)$. Differentiating \eqref{eq:bundle-descent} at $x$ and restricting to $\cH_x$ gives
\[
    (dF)_{b_1}=\bigl((dp_2)_x|_{\cH_x}\bigr)
    \circ\bigl((dp_1)_x|_{\cH_x}\bigr)^{-1}.
\]
Thus $(dF)_{b_1}$ is a linear isometry. Since $p_1$ is surjective, $F^*G_{B_2}=G_{B_1}$ on $B_1$. As $F$ is biholomorphic, this gives $F^*\omega_{B_2}=\omega_{B_1}$.

\textbf{Step 3. The fiber metrics.}\par\nopagebreak
(4) For $i=1,2$, the restriction of $\Phi_i$ to the slice over $b_i$ gives a biholomorphism
\[
    \iota_i\colon K_i\to L,\qquad \iota_i(\kappa)=\Phi_i(b_i,\kappa).
\]
Pulling back the second equality in \eqref{eq:bundle-metric-product} by $\kappa\mapsto(b_i,\kappa)$ gives $\iota_i^*(\omega|_L)=\omega_{K_i}$ since the base component is constant. Hence $\iota_2^{-1}\circ\iota_1$ is a holomorphic isometry from $(K_1,\omega_{K_1})$ to $(K_2,\omega_{K_2})$.
\eproof

\bremark The equation $p_2=F\circ p_1$ determines $F$ uniquely. The identification $\iota_2^{-1}\circ\iota_1$ of the typical fibers may depend on the chosen local trivializations.
\eremark

\section{Proofs of main results}

\subsection{The splitting of the universal cover for the initial metric}

\kh

Let $(M^n,\omega)$ satisfy the hypotheses of Theorem~\ref{A}. Write $\pi\colon\widetilde M\to M$ for the universal covering map and $\Delta=\operatorname{Deck}(\pi)$. We first separate the maximal Euclidean factor in the splitting used in \cite[Section~4.C]{WangHBSC}.

\bproposition\label{prop:initial-splitting}
Under the above hypotheses, the following statements hold.

(1) The splitting \eqref{eq:cover-splitting} holds with the factors in Theorem~\ref{A}(1). In particular, the Riemannian metric associated with $\eta$ admits no nonzero global parallel real vector field on $\C^r$.

(2) Every holomorphic isometry of $(\widetilde M,\pi^*\omega)$ acts separately on the three factors in \eqref{eq:cover-splitting} by holomorphic isometries.
\eproposition

\bproof
\textbf{Step 1. The compact factor.}\par\nopagebreak
(1) Endow $\widetilde M$ with the lifted complex structure. Since $\pi$ is a local holomorphic isometry, $\HBSC(\pi^*\omega)\geq0$. Given a geodesic $\widetilde c$ in $\widetilde M$ defined near $0$, extend $\pi\circ\widetilde c$ to a geodesic on $\R$ by completeness of $M$. Its lift through $\widetilde c(0)$ at time $0$ is a geodesic and agrees with $\widetilde c$ by uniqueness of path lifting. Thus $\widetilde M$ is complete by Hopf--Rinow. It is noncompact since it maps onto $M$.

(2) We can thus apply \cite[Theorem~1.5]{WangHBSC} to the simply connected manifold $\widetilde M$. This gives a holomorphic isometric splitting
\[
    (\widetilde M,\pi^*\omega)\cong(S,\omega_S)\times(K,\omega_K),
    \qquad S\simeq\C^\ell,\qquad \ell=n-\dim_{\C}K\geq1 .
\]
Both factors are complete and simply connected with nonnegative HBSC. Here $K$ is a point or is biholomorphic to a simply connected compact Hermitian symmetric space. The induced metric on $K$ need not be locally symmetric, as in Example~\ref{ex:infinite-images} below.

In the proof of \cite[Theorem~1.5]{WangHBSC}, Mok's uniformization theorem~\cite{Mok88} gives the biholomorphic type of $K$ when $\dim_{\C}K>0$. The identification $S\simeq\C^\ell$ uses \cite[Theorem~1.1]{OpenAI26} on the irreducible nonflat factors of $S$ at a fixed positive time. Here we split the initial metric on $S$. The same biholomorphic splitting of $\widetilde M$ is used in \cite[Section~2.B, (2.1)]{WangOka} to establish the Oka property.

(3) Every holomorphic map from a compact connected complex manifold to $S$ is constant, by the maximum principle applied to its coordinate functions in $\C^\ell$. In particular, $S$ contains no positive-dimensional compact complex submanifold.

\textbf{Step 2. The Euclidean and nonflat factors.}\par\nopagebreak
(4) Let $G_S$ and $J$ denote the Riemannian metric and complex structure of $(S,\omega_S)$. Since $S$ is complete and simply connected, the de Rham decomposition theorem \cite[Section~7, Th\'eor\`emes~II and~III]{deRham52} gives a Riemannian product of a Euclidean factor, possibly a point, and finitely many irreducible nonflat factors. Each factor is complete and simply connected. In the flat case $S$ is Euclidean, and in the irreducible nonflat case we take $S$ as the sole factor.

(5) At any point of the product, let $D$ be the real tangent space to an irreducible nonflat factor. By the product connection, loops varying only in this factor realize its holonomy group on $D$ and act trivially on $D^\perp$. This representation on $D$ is irreducible by construction. It is nontrivial since trivial holonomy would give a parallel frame and hence flatness. Thus the common fixed subspace in the full tangent space is exactly $D^\perp$. Since $J$ is parallel, it commutes with these holonomy transformations and preserves $D^\perp$. By orthogonality it also preserves $D$. This holds even when some factors are isometric.

The Euclidean distribution is therefore $J$-invariant. It is spanned by global parallel fields. Indeed, their values are fixed by holonomy, and all constant fields on the Euclidean factor extend to parallel fields on $S$.

(6) Along a path fixing one factor coordinate, parallel transport is the identity on the corresponding summand. Since $J$ is parallel and the other factors are connected, its restriction to this summand depends only on that coordinate. Each induced orthogonal almost complex structure is parallel for the torsion-free factor connection. Its fundamental form is therefore closed and its Nijenhuis tensor vanishes. By Newlander--Nirenberg it is integrable, so the splitting is holomorphic and isometric.

On the Euclidean factor $J$ is constant, so its real dimension is even, say $2k$. Choose orthonormal coordinates $(u^\alpha,v^\alpha)_{\alpha=1}^k$ with $J\partial_{u^\alpha}=\partial_{v^\alpha}$. The complex coordinates $z^\alpha=(u^\alpha+\sq v^\alpha)/\sqrt{2}$ give the form $\omega_{\mathrm{Euc}}$. Thus
\[
    (S,\omega_S)\cong(\C^k,\omega_{\mathrm{Euc}})\times(S_0,\omega_{S_0}),
    \qquad r:=\dim_{\C}S_0=\ell-k .
\]
Here $S_0$ is the product of the irreducible nonflat factors, all noncompact by (3) since their slices are complex submanifolds of $S$. By (5), $S_0$ has no nonzero global parallel field. Nor does $K$. The metric dual of a parallel field on $K$ is closed, hence exact by simple connectivity. Its potential attains a maximum, so the field vanishes there and hence everywhere. By the product connection, every global parallel field on $\widetilde M$ is therefore tangent to $\C^k$, which proves maximality.

(7) If $r>0$, then $S_0$ is complete, simply connected and noncompact. Its slices are totally geodesic complex submanifolds of $S$, so $\HBSC(\omega_{S_0})\geq0$ by the product curvature formula. Apply \cite[Theorem~1.5]{WangHBSC} to $S_0$. Any positive-dimensional compact factor would embed holomorphically in $S$, contrary to (3). Thus we obtain a biholomorphism $\Phi\colon S_0\to\C^r$. Setting $\eta=(\Phi^{-1})^*\omega_{S_0}$ makes $\Phi$ a holomorphic isometry. If $r=0$, the empty product $S_0$ is a point and we take $\eta=0$ on $\C^0$.

\textbf{Step 3. Preservation of the three factors.}\par\nopagebreak
(8) Let $F$ be a holomorphic isometry of $S\times K$. By (3), the $S$-component of $F$ is constant on each $K$-slice. Applying the same argument to $F^{-1}$ shows that $F$ maps each such slice onto another. Hence $dF$ preserves the tangent distribution of the $K$-slices and its orthogonal complement, the tangent distribution of the $S$-slices. The $K$-component of $F$ therefore has zero differential along each connected $S$-slice and is constant there. Thus $F=F_S\times F_K$. Restricting $F$ and $F^{-1}$ to the factor slices shows that $F_S$ and $F_K$ are holomorphic isometries.

(9) The isometry $F_S$ preserves the Levi--Civita connection of $G_S$, hence the space of global parallel fields. By (5), $dF_S$ preserves the Euclidean distribution and its orthogonal complement. By connectedness of the slices, the first component of $F_S$ is constant along each $\C^r$-slice and the second along each $\C^k$-slice. As in (8), both factor maps are holomorphic isometries. This includes point factors and does not preclude permutations of holomorphically isometric irreducible factors within $(\C^r,\eta)$.

For a related decomposition of the deck action using parallel distributions in the setting of holomorphic vector bundles over compact bases, see \cite[proof of Lemma~3.3, (3.10)--(3.12)]{XWang26}.
\eproof

\subsection{Compactness of the holomorphic isometry groups}

\subsubsection{Holomorphic isometries of a complete K\"ahler manifold}

\kh

For a complete K\"ahler manifold $(X,\omega_g)$, write $\mathcal I(X,\omega_g)$ for its group of holomorphic isometries with the compact-open topology. The first assertion below expresses properness of the action. For isometry groups of proper metric spaces, see \cite[Section~2]{Kramer22}. We give a direct proof, adapting the compactness argument for cyclic groups in \cite[proof of Lemma~2.1, Step~2]{WangRicci}.

The second assertion uses disjoint translates of equal positive measure. Compare the argument following \cite[Theorem~1.2]{DatarPingaliSeshadri26}, spelled out in \cite[Section~6.4]{Xu26} using disjoint lifts of an evenly covered ball. Here properness allows us to choose disjoint translates if the group is noncompact, even when it is not discrete.

\blemma\label{lem:isometry-compactness}
Let $D_1,D_2\subseteq X$ be compact. Then the set
\[
    \mathcal T(D_1,D_2)=\{a\in\mathcal I(X,\omega_g):a(D_1)\cap D_2\ne\varnothing\}
\]
is compact. In particular, $\mathcal I(X,\omega_g)$ is compact if $X$ is compact or if $X$ carries a finite $\mathcal I(X,\omega_g)$-invariant Borel measure positive on every nonempty open set.
\elemma

\bproof
\textbf{Step 1. Compactness of $\mathcal T(D_1,D_2)$.}\par\nopagebreak
(1) If either compact set is empty, the assertion is immediate. Otherwise, given a sequence $a_m$ in $\mathcal T(D_1,D_2)$, choose $x_m\in D_1$ with $a_m(x_m)\in D_2$. Passing to a subsequence, assume $x_m\to x\in D_1$ and $a_m(x_m)\to y\in D_2$. Fix $o\in X$ and put $L_j=\max_{z\in D_j}d_g(o,z)$ for $j=1,2$. Then
\[
    d_g(o,a_m^{-1}(o))=d_g(o,a_m(o))
    \leq d_g(o,a_m(x_m))+d_g(x_m,o)\leq L_2+L_1 .
\]
Thus all $a_m$ and $a_m^{-1}$ send the closed ball of radius $L>0$ about $o$ into the concentric closed ball of radius $L+L_1+L_2$, compact by Hopf--Rinow.

(2) Both families are equicontinuous. Applying the Arzel\`a--Ascoli theorem on closed balls about $o$ of increasing integer radii and taking a common diagonal subsequence, we obtain $a_m\to a$ and $a_m^{-1}\to b$ uniformly on compact sets. Both limits preserve distances. For each $z\in X$,
\[
    d_g(a_m(b(z)),z)=d_g(b(z),a_m^{-1}(z))\longrightarrow0 .
\]
Thus $a\circ b=\operatorname{id}_X$, and interchanging the two sequences gives $b\circ a=\operatorname{id}_X$.

(3) By continuity of $a$ and uniform convergence on compact sets, each point has a relatively compact coordinate neighborhood $W$ such that $a(\overline W)$ and $a_m(\overline W)$ lie in a common compact subset of one target chart for all large $m$. Thus the coordinate maps converge uniformly on $W$. The Weierstrass convergence theorem gives holomorphicity of $a$ and local uniform convergence of the first derivatives. Thus $a^*\omega_g=\lim_{m\to\infty}a_m^*\omega_g=\omega_g$. The same argument gives holomorphicity of $b$. Finally,
\[
    d_g(a_m(x),y)\leq d_g(x,x_m)+d_g(a_m(x_m),y)\longrightarrow0 .
\]
Hence $a(x)=y$, so $a\in\mathcal T(D_1,D_2)$. This proves compactness since the compact-open topology is metrizable using the same exhaustion by balls.

Let $D\subseteq X\times X$ be compact with projections $D_1,D_2$. Its preimage under the continuous map $(a,z)\mapsto(z,a(z))$ is closed in the compact set $\mathcal T(D_1,D_2)\times D_1$. Thus the action is proper.

\textbf{Step 2. Compactness of the group.}\par\nopagebreak
(4) If $X$ is compact, take $D_1=D_2=X$. Now suppose that $\mu$ is a measure as in the statement and that $\mathcal I(X,\omega_g)$ is noncompact. Choose a nonempty relatively compact open set $U\subset X$ and set $\tau_1=\operatorname{id}_X$. Given $\tau_1,\ldots,\tau_m$, choose
\[
    \tau_{m+1}\in\mathcal I(X,\omega_g)\setminus
    \bigcup_{\alpha=1}^m\mathcal T(\overline U,\tau_\alpha(\overline U)).
\]
This is possible since the union is compact by Step~1. By construction the sets $\tau_m(U)$ are pairwise disjoint, and invariance gives $\mu(\tau_m(U))=\mu(U)>0$ for all $m$. This contradicts $\mu(X)<\infty$.
\eproof

\subsubsection{A finite invariant measure from the flow}

\kh

For $r>0$, we use the Ricci form at a small positive time to construct an invariant measure on $\C^r$. In \cite[Section~3.C]{WangRicci}, positivity of the initial Ricci form at one point excludes a flat factor at small positive times. Here we use the absence of nonzero global parallel vector fields for the initial metric, without assuming that the initial Ricci form is positive definite at any point. For complete flows with bounded nonnegative HBSC on simply connected noncompact manifolds, Cao \cite[Section~2]{Cao04} splits off the flat factor at positive times. Yu \cite{Yu13} shows that its complex codimension equals the maximum rank of the initial complex Ricci tensor.

\bproposition\label{prop:compact-groups}
For the factors in Proposition~\ref{prop:initial-splitting}, the holomorphic isometry groups $\mathcal I_r:=\mathcal I(\C^r,\eta)$ and $\mathcal I_K:=\mathcal I(K,\omega_K)$ are compact.
\eproposition

\bproof
Since $K$ is compact, Lemma~\ref{lem:isometry-compactness} gives compactness of $\mathcal I_K$. If $r=0$, then $\mathcal I_r$ is trivial. Assume henceforth that $r>0$. Let $g$ be the K\"ahler metric with $\omega_g=\eta$ and $G$ its associated Riemannian metric.

\textbf{Step 1. A complete K\"ahler--Ricci flow on $\C^r$.}\par\nopagebreak
(1) The manifold $(\C^r,\eta)$ is complete, simply connected and noncompact with nonnegative HBSC. In the splitting of Ni and Tam \cite[Theorem~4.2(i) and Remark~4.1(a)]{NiTam03}, the compact factor must be a point by the maximum principle applied to the coordinate functions on each compact factor slice. Hence there is a smooth strictly plurisubharmonic function $\psi_0$ on $\C^r$ with bounded gradient. Fix $o\in\C^r$. Integrating along a minimizing geodesic from $o$ to $x$ gives
\[
    \psi_0(x)\leq A_{\psi_0}(1+d_g(o,x)),\qquad
    A_{\psi_0}:=\max\{1,|\psi_0(o)|,\sup_{\C^r}|d\psi_0|_G\}.
\]
This verifies \cite[(2.1)]{WangHBSC} without requiring $\psi_0$ to be an exhaustion.

(2) By \cite[Theorem~2.1]{WangHBSC} applied to $(\C^r,\eta,o,\psi_0)$, there is a complete K\"ahler--Ricci flow $h_t$ on $\C^r$, smooth up to $t=0$, with $\eta_t=\omega_{h_t}$ satisfying
\[
    \eta_0=\eta,\qquad \partial_t\eta_t=-\Ric(\eta_t),\qquad
    0<\eta_t\leq\eta,\qquad \HBSC(\eta_t)\geq0\quad(t\geq0).
\]
Write $G_t$ for the associated Riemannian metric, so $G_0=G$. For radius $L>0$, put
\[
    B_L=B_g(o,L),\qquad V(L)=\operatorname{Vol}_g B_L,\qquad
    dV_g=\frac{\eta^r}{r!}.
\]
Since the eigenvalues of $h_t$ relative to $g$ lie in $(0,1]$, their product $\eta_t^r/\eta^r$ is at most one. Thus the logarithmic volume loss $\rho(x,t)=\log(\eta^r(x)/\eta_t^r(x))$ is nonnegative. By \cite[Theorem~2.1(6), (2.5)]{WangHBSC}, for every finite $T>0$ there is a constant $C_T>0$ such that
\begin{equation}\label{eq:initial-ball-average}
    \sup_{0\leq t\leq T}\frac{1}{V(L)}
    \int_{B_L}\rho(x,t)\,dV_g(x)\leq C_T L\qquad(L\geq1).
\end{equation}
Here $C_T$ can be chosen in terms of $r,T$ and the constants $C_u,C_{\sigma_o},C_{\log}$ in \cite[Lemmas~2.2--2.4]{WangHBSC} for the auxiliary exhaustion $u$ and a single holomorphic $r$-form $\sigma_o$ with $\sigma_o(o)\ne0$. In particular, $C_T$ is independent of $L$ and $t\in[0,T]$.

\textbf{Step 2. Invariance under the initial holomorphic isometries.}\par\nopagebreak
(3) As in \cite[Section~3.B, Steps~3--4]{WangRicci}, fix $f\in\mathcal I_r$ and compare $\eta_t$ with $\widehat\eta_t=f^*\eta_t$. In the standard coordinates on $\C^r$ we have
\[
    \det\bigl((f^*h_t)_{i\bar j}(x)\bigr)
    =\det\bigl((h_t)_{i\bar j}(f(x))\bigr)\,|\operatorname{Jac}_{\C}f(x)|^2 ,
\]
where $\operatorname{Jac}_{\C}f:=\det[\partial_j f^i]_{i,j=1}^r$ is holomorphic and nowhere zero. Thus $\log|\operatorname{Jac}_{\C}f|^2$ is pluriharmonic, so $\Ric(\widehat\eta_t)=f^*\Ric(\eta_t)$. As $f$ is independent of $t$ and $f^*\eta=\eta$, the pullback flow is smooth up to $t=0$ and satisfies
\[
    \widehat\eta_0=\eta,\qquad
    \partial_t\widehat\eta_t=-\Ric(\widehat\eta_t),\qquad
    0<\widehat\eta_t\leq\eta .
\]
Taking the trace with respect to the pulled-back metric gives $R_{\widehat\eta_t}=R_{\eta_t}\circ f\geq0$, since $\HBSC(\eta_t)\geq0$ implies $\Ric(\eta_t)\geq0$ by \eqref{eq:real-complex-ricci}.

(4) Fix a finite $T>0$. We check the ball averages for both flows using the same center $o$ and initial measure $dV_g$. Pulling back $\eta^r=e^{\rho(\cdot,t)}\eta_t^r$ gives
\[
    \widehat\rho(x,t):=\log\frac{\eta^r(x)}{\widehat\eta_t^r(x)}
    =\rho(f(x),t).
\]
Let $\delta_f:=d_g(o,f(o))$ be the displacement of $o$. Since $f^*\eta=\eta$, $f^*dV_g=dV_g$ and $f(B_L)=B_g(f(o),L)\subseteq B_{L+\delta_f}$. Since $\Ric_G\geq0$ by \eqref{eq:real-complex-ricci}, Bishop--Gromov comparison in real dimension $2r$ \cite{Petersen16} gives $V(L+\delta_f)/V(L)\leq(1+\delta_f/L)^{2r}$. For $L\geq1$ and $0\leq t\leq T$, we use $\rho\geq0$ and \eqref{eq:initial-ball-average} at radius $L+\delta_f$ to obtain
\begin{align*}
    \frac{1}{V(L)}\int_{B_L}\widehat\rho(x,t)\,dV_g(x)
    &=\frac{1}{V(L)}\int_{f(B_L)}\rho(y,t)\,dV_g(y)\\
    &\leq C_T(L+\delta_f)\frac{V(L+\delta_f)}{V(L)}\\
    &\leq C_T L(1+\delta_f/L)^{2r+1}\\
    &\leq C_T(1+\delta_f)^{2r+1}L .
\end{align*}
Thus $\eta_t$ and $\widehat\eta_t$ satisfy the bound in \cite[(2.65)]{WangHBSC} with constants $C_T$ and $C_T(1+\delta_f)^{2r+1}$, respectively. The constants in \cite[Proposition~2.13]{WangHBSC} may depend on the individual flows, so no uniform bound on $\delta_f$ is needed. As $T$ was arbitrary, that proposition applies on $[0,\infty)$ with the common initial data $(\C^r,\eta,o,\psi_0)$. Hence
\begin{equation}\label{eq:flow-invariance}
    f^*\eta_t=\eta_t\qquad(f\in\mathcal I_r,\ t\geq0).
\end{equation}
We have used neither $f(o)=o$ nor $\psi_0\circ f=\psi_0$.

\textbf{Step 3. Exclusion of a flat factor at small positive times.}\par\nopagebreak
(5) We claim that for this flow there exists $\varepsilon>0$ such that $G_t$ admits no nonzero global parallel real vector field for $0<t<\varepsilon$. Otherwise, there are positive times $t_m\downarrow0$ and nonzero global $G_{t_m}$-parallel real vector fields $Z_m$. Each $Z_m$ has constant $G_{t_m}$-norm, so $Z_m(o)\ne0$. Rescale by constants so that $|Z_m(o)|_G=1$. By compactness of the unit sphere for the fixed metric $G$ at $o$, we may pass to a subsequence with $Z_m(o)\to v\in T_{\R,o}\C^r$ and $|v|_G=1$.

(6) Write $\mathcal P_t(c)$ for $G_t$-parallel transport along a piecewise smooth path $c$. Fix any such loop based at $o$. By Step~1, $G_{t_m}\to G$ in $C^1$ on compact sets. Since $G$ is positive definite, the inverse metric matrices and the Christoffel symbols converge locally uniformly. Subdivide $c$ into finitely many smooth segments lying in coordinate charts. The coefficients of the parallel transport equation converge uniformly on each segment, so continuous dependence for linear ODEs gives $\mathcal P_{t_m}(c)\to\mathcal P_0(c)$. Thus
\[
    \mathcal P_0(c)v
    =\lim_{m\to\infty}\mathcal P_{t_m}(c)Z_m(o)
    =\lim_{m\to\infty}Z_m(o)=v .
\]
The subsequence in (5) was chosen independently of $c$, so the same $v$ is fixed by every loop at $o$. For any two piecewise smooth paths $c_1,c_2$ from $o$ to $x$, following $c_1$ and then $c_2$ in reverse gives $\mathcal P_0(c_2)^{-1}\mathcal P_0(c_1)v=v$. Thus $Z(x):=\mathcal P_0(c_1)v$ is well defined. In a normal neighborhood, transport first to its center and then along radial geodesics. Smooth dependence on the endpoint shows that $Z$ is smooth. Path independence makes $Z$ parallel along every curve. Since $Z(o)=v\ne0$, this contradicts Proposition~\ref{prop:initial-splitting}(1).

\textbf{Step 4. The Ricci measure at a fixed positive time.}\par\nopagebreak
(7) Fix $0<t_*<\varepsilon$. Apply \cite[Proposition~3.1]{WangHBSC} to the flow of Step~1 on the simply connected manifold $\C^r$. Step~3 excludes any Euclidean factor of positive dimension, since it would yield a nonzero global $G_{t_*}$-parallel field. Thus we have a holomorphic isometry
\[
    F_{t_*}\colon\prod_{\alpha=1}^s(Y_\alpha,\sigma_\alpha)
       \longrightarrow(\C^r,\eta_{t_*}),\qquad
    m_\alpha:=\dim_{\C}Y_\alpha\geq1,\qquad
    \sum_{\alpha=1}^s m_\alpha=r .
\]
Since $r>0$, we have $s\geq1$. Each factor is complete, simply connected, noncompact and nonflat, with irreducible real holonomy representation. Thus $\HBSC(\sigma_\alpha)>0$ by \cite[Proposition~3.6(2)]{WangHBSC}. We use only this fixed time slice and do not identify its irreducible factors with those at $t=0$.

(8) Fix a factor $(Y_\alpha,\sigma_\alpha)$ and write $J$ and $\mathcal R$ for its complex structure and curvature tensor of type $(0,4)$. For real unit vectors $a,b$ at the same point, the first Bianchi identity and the K\"ahler symmetries give
\[
    \mathcal R(a,b,b,a)+\mathcal R(a,Jb,Jb,a)
    =\mathcal R(a,Ja,Jb,b)>0 .
\]
After division by $1+\langle a,b\rangle^2+\langle a,Jb\rangle^2$, the minimum over all such pairs at each point is positive by compactness. This verifies the curvature hypothesis in the convention of \cite[Section~2.2]{DatarPingaliSeshadri26}.

Set $\theta_\alpha=\Ric(\sigma_\alpha)$. By \eqref{eq:real-complex-ricci}, $\theta_\alpha>0$, so $\theta_\alpha^{m_\alpha}/m_\alpha!$ is a positive volume form. The theorem of Datar, Pingali and Seshadri \cite[Theorem~1.1]{DatarPingaliSeshadri26} gives finiteness of $\int_{Y_\alpha}\theta_\alpha^{m_\alpha}$ on each complete noncompact factor. Thus
\[
    0<\int_{Y_\alpha}\frac{\theta_\alpha^{m_\alpha}}{m_\alpha!}<\infty .
\]
When $s>1$, the theorem does not apply directly to the product since mixed bisectional curvatures vanish.

(9) Put $\theta=\Ric(\eta_{t_*})$ on $\C^r$ and let $\operatorname{pr}_\alpha$ denote the projection onto $Y_\alpha$. Since $F_{t_*}^*\eta_{t_*}=\sum_{\alpha=1}^s\operatorname{pr}_\alpha^*\sigma_\alpha$, the metric determinant in product coordinates is the product of the block determinants. Taking logarithms and applying $-\sq\partial\bpartial$ gives
\[
    F_{t_*}^*\theta=\Ric(F_{t_*}^*\eta_{t_*})
    =\sum_{\alpha=1}^s\operatorname{pr}_\alpha^*\theta_\alpha .
\]
Each summand is positive definite on its own factor and vanishes in the other directions. Hence $F_{t_*}^*\theta>0$ and $\theta>0$. In the expansion of $(F_{t_*}^*\theta)^r$, the exponent of the $\alpha$-th summand must be at most $m_\alpha$ for a term to be nonzero. Since $\sum_\alpha m_\alpha=r$, the only surviving term has exponents $m_1,\ldots,m_s$ and coefficient $r!/(m_1!\cdots m_s!)$. Thus
\[
    F_{t_*}^*\left(\frac{\theta^r}{r!}\right)
    =\bigwedge_{\alpha=1}^s\operatorname{pr}_\alpha^*
      \left(\frac{\theta_\alpha^{m_\alpha}}{m_\alpha!}\right).
\]

(10) Let $\mu$ be the Borel measure on $\C^r$ defined by the smooth positive volume form $\theta^r/r!$. Every nonempty open set has positive measure. By change of variables under $F_{t_*}$ and Tonelli's theorem,
\[
    0<\mu(\C^r)=\prod_{\alpha=1}^s\left(
        \int_{Y_\alpha}\frac{\theta_\alpha^{m_\alpha}}{m_\alpha!}
    \right)<\infty .
\]
The same product formula occurs in the proof of \cite[Proposition~6.4]{Xu26}. For $r\geq2$, applying that proposition to the complete time slice $(\C^r,\eta_{t_*})$ also gives $\mu(\C^r)<\infty$ directly under nonnegative HBSC. The splitting at $t_*$ ensures that the density is everywhere positive.

For every $f\in\mathcal I_r$, \eqref{eq:flow-invariance} gives
\[
    f^*\theta=\Ric(f^*\eta_{t_*})=\Ric(\eta_{t_*})=\theta .
\]
Hence $f^*(\theta^r/r!)=\theta^r/r!$, so $\mu$ is $\mathcal I_r$-invariant even if $f$ permutes factors at $t_*$. Applying Lemma~\ref{lem:isometry-compactness} to the initial metric $\eta$ and this measure gives the compactness of $\mathcal I_r$.
\eproof

In \eqref{eq:cover-splitting}, the factor complementary to the maximal Euclidean factor $\C^k$ is
\[
    Y=\C^r\times K,\qquad
    \omega_Y=\operatorname{pr}_{\C^r}^*\eta+\operatorname{pr}_K^*\omega_K .
\]
The product action gives an isomorphism of topological groups
\[
    \mathcal I_r\times\mathcal I_K\longrightarrow\mathcal I(Y,\omega_Y),
    \qquad (f,a)\longmapsto f\times a .
\]
Indeed, the homomorphism is injective since $f\times a$ determines both $f$ and $a$. Every holomorphic isometry of $Y$ extends by the identity on $\C^k$ to a holomorphic isometry of $\widetilde M$. By Proposition~\ref{prop:initial-splitting}(2), it therefore acts separately on $\C^r$ and $K$, proving surjectivity. The map is continuous since uniform convergence on the two projections of a compact subset of $Y$ implies uniform convergence of the product maps on that subset. The domain is compact by Proposition~\ref{prop:compact-groups} and the target is Hausdorff, so the map is a homeomorphism. In particular, $\mathcal I(Y,\omega_Y)$ is compact.

\subsection{The quotient structure and the holomorphic fiber bundle}

\kh

\noindent\textit{Proof of Theorem~\ref{A}.}
Fix the splitting \eqref{eq:cover-splitting} given by Proposition~\ref{prop:initial-splitting}. We project the deck group to the isometry group of the Euclidean factor, as in Zheng's proof of \cite[Corollary~5.1]{NiTam03}. Chau and Tam \cite[Section~3]{ChauTam11} use a similar projection for long-time K\"ahler--Ricci flows with uniformly bounded nonnegative HBSC and additional curvature assumptions. Here proper discontinuity and Proposition~\ref{prop:compact-groups} give finiteness of the kernel, and torsion-freeness gives injectivity. We then construct the two quotients as in \cite[Section~4.C, Step~3]{WangHBSC}.

\subsubsection{The action on the Euclidean factor}

\kh\par\nopagebreak
\textbf{Step 1. Projection of the deck group.}\par\nopagebreak
(1) Since $\pi$ is a universal covering, $\Delta$ acts freely and transitively on each fiber. For any compact sets $D_1,D_2\subseteq\widetilde M$, only finitely many $\delta\in\Delta$ satisfy $\delta D_1\cap D_2\ne\varnothing$. Indeed, otherwise we could choose distinct $\delta_m$ and $x_m\in D_1$ with $\delta_m x_m\in D_2$ and, after passing to a subsequence, $x_m\to x$ and $\delta_m x_m\to y$. Then $\pi(x)=\pi(y)$. Choose a connected evenly covered neighborhood $U$ of this point. For all large $m$, the points $x_m$ and $\delta_m x_m$ lie in the sheets $V_x$ and $V_y$ over $U$ containing $x$ and $y$, respectively. Since deck transformations permute sheets and preserve $\pi$, we have
\[
    \delta_m(V_x)=V_y,\qquad
    \delta_m|_{V_x}=(\pi|_{V_y})^{-1}\circ(\pi|_{V_x})
\]
for every sufficiently large $m$. Thus all such $\delta_m$ agree on $V_x$ and hence agree everywhere by uniqueness of lifts, a contradiction.

(2) Each $\delta\in\Delta$ is a holomorphic isometry for $\pi^*\omega$. By Proposition~\ref{prop:initial-splitting}, write
\[
    \delta(z,w,\kappa)=
    \bigl(e_\delta(z),\widetilde f_\delta(w),\widetilde a_\delta(\kappa)\bigr),
    \qquad \widetilde f_\delta\in\mathcal I_r,\quad
    \widetilde a_\delta\in\mathcal I_K .
\]
The Euclidean component $e_\delta\colon\C^k\to\C^k$ is a holomorphic Euclidean isometry. The map $z\mapsto e_\delta(z)-e_\delta(0)$ fixes $0$ and maps every straight line through $0$ to the line with initial velocity $d e_\delta|_0$. Hence
\[
    e_\delta(z)=A_\delta z+c_\delta,
    \qquad c_\delta=e_\delta(0),
\]
where $A_\delta=d e_\delta|_0$ is complex linear and unitary. Composition now gives a homomorphism
\[
    \lambda\colon\Delta\longrightarrow\mathrm U(k)\ltimes\C^k,\qquad
    \lambda(\delta)=(A_\delta,c_\delta)
\]
with the multiplication law in Theorem~\ref{A}(2).

(3) Let $Q\subseteq\mathrm U(k)\ltimes\C^k$ be compact. Fix $w_0\in\C^r$, $\kappa_0\in K$ and put $\widetilde x_0=(0,w_0,\kappa_0)$. For $\lambda(\delta)\in Q$ we have
\[
    \delta\widetilde x_0\in
    \{c:(A,c)\in Q\}\times\mathcal I_r w_0\times\mathcal I_K\kappa_0 .
\]
The right-hand side is compact by Proposition~\ref{prop:compact-groups} and continuity of evaluation. Applying (1) with $D_1=\{\widetilde x_0\}$ and $D_2$ equal to this compact set shows that $\lambda^{-1}(Q)$ is finite.

(4) In particular, $\ker\lambda$ is finite. By \cite[Theorem~1.9(5)]{WangHBSC}, $\pi_1(M)$ is torsion-free under the hypotheses of Theorem~\ref{A}. Since $\Delta\cong\pi_1(M)$, the kernel is trivial. Moreover, $\Gamma:=\lambda(\Delta)$ meets every compact set in a finite set, so it is closed and discrete in the locally compact group $\mathrm U(k)\ltimes\C^k$. Thus $\lambda$ identifies $\Delta$ with the torsion-free group $\Gamma$. For $k=0$ the target is trivial, so $M$ is simply connected.

\textbf{Step 2. Freeness and proper discontinuity.}\par\nopagebreak
(5) Let $D\subseteq\C^k$ be compact and choose $L>0$ with $|z|\leq L$ on $D$. If $z,\gamma z\in D$, then
\[
    |c_\gamma|=|\gamma z-A_\gamma z|\leq2L .
\]
The pairs $(A_\gamma,c_\gamma)$ satisfying this bound lie in a compact subset of $\mathrm U(k)\ltimes\C^k$. Thus (3) gives proper discontinuity on $\C^k$. Taking $D$ to be a singleton shows that every stabilizer is finite and hence trivial by torsion-freeness.

(6) For each $\gamma\in\Gamma$, let $\delta$ be the unique element of $\Delta$ with $\lambda(\delta)=\gamma$. Set $f_\gamma=\widetilde f_\delta$ and $a_\gamma=\widetilde a_\delta$. By (2) these assignments are homomorphisms and the action is \eqref{eq:deck-action}. Their images have compact closure by Proposition~\ref{prop:compact-groups}. Example~\ref{ex:infinite-images} below shows that both images can be infinite and that $\omega_K$ need not be locally symmetric.

\subsubsection{The two quotients and the local product metrics}

\kh\par\nopagebreak
\textbf{Step 3. Construction of the base and the projection.}\par\nopagebreak
(7) Use the identification $S=\C^k\times\C^r$ of Proposition~\ref{prop:initial-splitting}, with its product form $\omega_S$. The action $\gamma(z,w)=(\gamma z,f_\gamma(w))$ on $S$ is free and properly discontinuous by (5), since any fixed point or intersection of translates of a compact set projects to one on $\C^k$. Put
\[
    B=S/\Gamma,\qquad q\colon S\to B,\qquad
    p\colon M=(S\times K)/\Gamma\to B,\qquad p([z,w,\kappa])=[z,w].
\]
Here we use the quotient identification given by $\pi$. The map $p$ is well defined and surjective, with $p\circ\pi=q\circ\operatorname{pr}_S$.

(8) Let $x\in S$ and choose a relatively compact neighborhood $D$ of $x$. Only finitely many nonidentity $\gamma\in\Gamma$ satisfy $\gamma(D)\cap D\ne\varnothing$. Shrinking a connected neighborhood $V\subset D$ of $x$ if necessary, we may arrange that $V\cap\gamma(V)=\varnothing$ for each of these finitely many $\gamma$. Then the translates $\gamma(V)$ are pairwise disjoint, because $\gamma(V)\cap\delta(V)\ne\varnothing$ would imply $V\cap\delta^{-1}\gamma(V)\ne\varnothing$. Thus $q|_V$ is a homeomorphism onto the open set $q(V)$ and $q$ is a covering.

To see that $B$ is Hausdorff, let $x,y\in S$ lie in distinct $\Gamma$-orbits, and choose relatively compact neighborhoods $D_x,D_y$. Only finitely many $\gamma$ satisfy $\gamma(D_x)\cap D_y\ne\varnothing$. For each of them, $\gamma(x)\ne y$, so we can shrink neighborhoods $V_x\subset D_x$ and $V_y\subset D_y$ so that $\gamma(V_x)\cap V_y=\varnothing$ for all such $\gamma$. The other translates are already disjoint by the choice of $D_x,D_y$. Hence $q(V_x)$ and $q(V_y)$ are disjoint. Since $q$ is open, the images of a countable basis give a countable basis of $B$. The local inverses of $q$ define complex charts using those of $S$, and the holomorphic isometries in (7) give a well-defined K\"ahler form $\omega_B$ with $q^*\omega_B=\omega_S$.

(9) Consequently $\dim_{\C}B=k+r=\ell$ and $\HBSC(\omega_B)\geq0$. A geodesic of $B$ lifts locally to a geodesic of $S$, which extends for all time by completeness. Its projection extends the original geodesic, so $B$ is complete. The identity in (7) gives holomorphicity of $p$ by taking local inverses of $\pi$. This proves \eqref{eq:quotient-structure}.

\textbf{Step 4. Local trivializations and properness.}\par\nopagebreak
(10) We use the local lifting argument of \cite[proof of Theorem~5.1(ii)]{NiTam03}, where the Busemann function is assumed to be an exhaustion and the universal cover has no Euclidean factor. In our setting, (7)--(9) give the covering needed for this argument. On a connected evenly covered open set $U\subseteq B$, choose a holomorphic section $s_U\colon U\to S$ of $q$ and set
\[
    \Phi_U\colon U\times K\longrightarrow p^{-1}(U),\qquad
    \Phi_U(b,\kappa)=\pi(s_U(b),\kappa).
\]
Every point of $q^{-1}(b)$ is of the form $\gamma s_U(b)$ for a unique $\gamma\in\Gamma$. Hence
\[
    \pi(\gamma s_U(b),\kappa)=\Phi_U(b,a_{\gamma^{-1}}(\kappa)).
\]
This gives surjectivity. Two points with the same image must have the same base point $b$, and the deck transformation relating their lifts fixes $s_U(b)$ in $S$. It is the identity by (7), so the two points coincide.

(11) Since $\pi$ is a local holomorphic isometry and $s_U^*\omega_S=\omega_B|_U$, the map $\Phi_U$ is a local holomorphic isometry satisfying both identities in \eqref{eq:local-product}. Its bijectivity makes it a holomorphic trivialization. On a connected component $V$ of $U\cap U'$, choose $\gamma$ such that $s_{U'}(b)=\gamma s_U(b)$ at one point of $V$. Uniqueness of lifts gives this identity on all of $V$. Thus
\[
    \Phi_U(b,\kappa)=\pi(\gamma s_U(b),a_\gamma(\kappa))
    =\Phi_{U'}(b,a_\gamma(\kappa))\qquad(b\in V).
\]
This proves the asserted transition formula with a single $\gamma$ on $V$.

(12) For a compact set $D\subseteq B$, choose finitely many open sets $V_\alpha$ covering $D$ with $\overline V_\alpha$ compact and contained in a trivializing set $U_\alpha$. Then
\[
    p^{-1}(D)=\bigcup_\alpha
    \Phi_{U_\alpha}\bigl((D\cap\overline V_\alpha)\times K\bigr)
\]
is compact. Hence $p$ is proper, and $B$ must be noncompact since $M$ is noncompact.

\textbf{Step 5. The induced map on fundamental groups.}\par\nopagebreak
(13) Since $S\simeq\C^\ell$, the map $q$ is the universal covering of $B$ and its covering space is contractible. Coverings induce isomorphisms on higher homotopy groups, so $\pi_j(B)=0$ for $j\geq2$. Both $\pi$ and $q$ have deck group $\Gamma$, since in each case $\Gamma$ acts transitively on every fiber and a deck transformation is determined by its value at one point.

(14) Use the base points $\widetilde x_0=(y_0,\kappa_0)$, $y_0=(0,w_0)$ and their projections. A loop in $M$ whose lift starts at $\widetilde x_0$ and ends at $\gamma\widetilde x_0$ projects under $p$ to a loop whose lift to $S$ starts at $y_0$ and ends at $\gamma y_0$, by (7). For both universal coverings the endpoint correspondence identifies the fundamental group with $\Gamma$. We take the product of loops in order of traversal. If the two elements are $\gamma_1,\gamma_2$, translating the second lift by $\gamma_1$ gives the lift of the second segment of the concatenation, so the product corresponds to $\gamma_1\gamma_2$. Thus $p_*$ is the identity under these identifications. Changing base points gives the same isomorphism statement for every $x\in M$. This proves Theorem~\ref{A}.\hfill$\square$

\bremark The universal cover $S\simeq\C^\ell$ of $B$ is Stein in the sense of Definition~\ref{def:stein}. The coordinate functions separate points and give global coordinates. They also bound each holomorphic hull of a compact set, and the hull is closed by definition. Since $K$ is compact and simply connected, Theorems~\ref{thm:bundle-uniqueness} and~\ref{thm:metric-bundle-uniqueness} therefore apply to any two bundle structures on $(M,\omega)$ obtained in Theorem~\ref{A}.
\eremark

\bexample\label{ex:infinite-images}
Both images in Theorem~\ref{A}(3) can be infinite even when $k=r=1$. In the same example $\omega_K$ need not be locally symmetric. Compare the translation and rotation in the example at the beginning of \cite[Section~3]{ChauTam11}. Here we also rotate the compact factor.

(1) Take $\C\times\C\times\mathbb P^1$ with the flat form $\omega_{\mathrm{Euc}}$ on the first factor and the form
\[
    \eta=\frac{\sq\,dw\wedge d\bar w}{1+|w|^2},
    \qquad \Ric(\eta)=\frac{\sq\,dw\wedge d\bar w}{(1+|w|^2)^2}
\]
on the second. Up to scaling, the second metric is Hamilton's cigar \cite{Hamilton88}. It is complete since the length of any curve from $0$ to radius $L$ is at least $\sqrt{2}\int_0^L(1+t^2)^{-1/2}\,dt$, which tends to infinity.

(2) On $K=\mathbb P^1$ set
\[
    s([u:v])=\frac{|u|^2}{|u|^2+|v|^2},\qquad
    \omega_K=e^s\omega_{\mathrm{FS}},\qquad
    \omega_{\mathrm{FS}}=\sq\partial\bpartial\log(1+|\zeta|^2)
    \quad(\zeta=u/v).
\]
In this chart $\sq\partial\bpartial s=(1-2s)\omega_{\mathrm{FS}}$ and $\Ric(\omega_{\mathrm{FS}})=2\omega_{\mathrm{FS}}$. Hence
\[
    \Ric(\omega_K)=(1+2s)\omega_{\mathrm{FS}}>0,\qquad
    R_{\omega_K}=(1+2s)e^{-s}.
\]
The nonconstant scalar curvature precludes local symmetry. In complex dimension one, positivity of the Ricci form is equivalent to positive HBSC. Hence the last two factors have positive HBSC. The product is therefore complete with nonnegative HBSC. Its Ricci form has kernel exactly tangent to the first copy of $\C$, so this is the maximal Euclidean factor.

(3) Choose $\alpha\in\R$ with $\alpha/(2\pi)$ irrational and take the cyclic group generated by
\[
    (z,w,[u:v])\longmapsto
    (z+1,e^{\sq\alpha}w,[e^{\sq\alpha}u:v]).
\]
This is a holomorphic isometry, and translation in the first factor makes the action free and properly discontinuous. The quotient is complete with nonnegative HBSC and is noncompact since $\operatorname{Im}z$ descends to an unbounded function. Since the product is simply connected, the cyclic group is the full deck group. Its generator acts with infinite order on each of the last two factors.
\eexample

\subsection{Invariant exhaustion functions and weak pseudoconvexity}

\kh

\noindent\textit{Proof of Theorem~\ref{B}.}
Fix the splitting and actions in Theorem~\ref{A}. For the Euclidean factor we use a flat version of the Busemann construction of Cheeger and Gromoll \cite{CheegerGromoll72}. For the plurisubharmonicity of Busemann functions under nonnegative HBSC and their smoothing by the heat equation, see Wu \cite{Wu79} and Ni and Tam \cite[Lemma~4.1]{NiTam03}, respectively. Here we work on the Euclidean cover, where radial convolution preserves both convexity and invariance. For general results on smooth approximation of convex and plurisubharmonic functions, see \cite{GreeneWu79}.

\subsubsection{A convex function on the Euclidean factor}

\kh\par\nopagebreak
\textbf{Step 1. Representatives of minimal norm.}\par\nopagebreak
(1) Write $q_k\colon\C^k\to\C^k/\Gamma$ for the quotient map. If $k=0$, take $\varphi=0$ and $D=\{0\}$. Suppose for Steps~1--3 that $k>0$. We use the real inner product
\[
    \langle z,z'\rangle_0=\operatorname{Re}\sum_{i=1}^k z^i\overline{(z')^i}
\]
associated with the coordinate norm $|z|$. Set
\[
    D=\{z\in\C^k:|z|\leq|\gamma z|\text{ for all }\gamma\in\Gamma\}.
\]
Every orbit meets $D$. Indeed, the closed ball of radius $|z|$ about $0$ contains $z$ and meets $\Gamma z$ in only finitely many points by Theorem~\ref{A}(2). A point of minimal norm among these minimizes the norm on the entire orbit.

(2) Since $|\gamma^{-1}z|=|z-c_\gamma|$, expanding the squared norms gives
\begin{equation}\label{eq:closest-representatives}
    z\in D\quad\Longleftrightarrow\quad
    2\langle z,c_\gamma\rangle_0\leq |c_\gamma|^2
    \quad\text{for all }\gamma\in\Gamma .
\end{equation}
Thus $D$ is closed and convex. A vector $v$ with $|v|\leq1$ satisfies $tv\in D$ for every $t\geq0$ precisely when $v$ belongs to
\[
    \mathcal A=\{v\in\C^k: |v|\leq1,\ 
    \langle v,c_\gamma\rangle_0\leq0\text{ for all }\gamma\in\Gamma\}.
\]

\textbf{Step 2. An invariant convex function with compact sublevel sets in $D$.}\par\nopagebreak
(3) Define
\begin{equation}\label{eq:affine-supremum}
    F_0(z)=\sup_{\gamma\in\Gamma,\,v\in\mathcal A}
            \langle v,\gamma z\rangle_0 .
\end{equation}
Since $0\in\mathcal A$ and
\[
    \langle v,\gamma z\rangle_0
    =\langle v,A_\gamma z\rangle_0+\langle v,c_\gamma\rangle_0\leq |z|,
\]
we have $0\leq F_0(z)\leq |z|$. Each function in the supremum is real affine with linear part of norm at most one. Hence $F_0$ is convex and $|F_0(z)-F_0(z')|\leq|z-z'|$. Right multiplication by any fixed $\gamma_0\in\Gamma$ permutes the elements of $\Gamma$, so $F_0(\gamma_0z)=F_0(z)$.

To see the relation with \cite[Section~4]{NiTam03}, let $d_0$ be the quotient distance induced by the coordinate norm. For any unit $v\in\mathcal A$, (2) gives $d_0([0],[tv])=t$ for $t\geq0$, so $t\mapsto[tv]$ is a minimizing ray. Its Busemann function is
\[
    \lim_{t\to\infty}\bigl(t-d_0([z],[tv])\bigr)
    =\lim_{t\to\infty}\sup_{\gamma\in\Gamma}\bigl(t-|\gamma z-tv|\bigr)
    =\sup_{\gamma\in\Gamma}\langle v,\gamma z\rangle_0 .
\]
Indeed, $t-|\gamma z-tv|$ is nondecreasing in $t$ by the triangle inequality and tends to $\langle v,\gamma z\rangle_0$, so we can interchange the suprema over $t$ and $\gamma$. Conversely, the lift starting at $0$ of any unit-speed ray from $[0]$ is a straight ray in $D$. By homogeneity in $v$, \eqref{eq:affine-supremum} therefore takes the supremum of these Busemann functions and the zero function. If there are no rays, $F_0=0$.

(4) Fix $c\in\R$. If $D\cap\{F_0\leq c\}$ were unbounded, we could choose $z_m$ in this set with $|z_m|\to\infty$ and, after passing to a subsequence, $z_m/|z_m|\to v$ with $|v|=1$. For each fixed $\gamma\in\Gamma$, \eqref{eq:closest-representatives} gives
\[
    \left\langle\frac{z_m}{|z_m|},c_\gamma\right\rangle_0
    \leq\frac{|c_\gamma|^2}{2|z_m|}\longrightarrow0.
\]
Thus $v\in\mathcal A$. Taking this $v$ and the identity in \eqref{eq:affine-supremum} yields
\[
    \frac{c}{|z_m|}\geq\frac{F_0(z_m)}{|z_m|}
    \geq\left\langle v,\frac{z_m}{|z_m|}\right\rangle_0\longrightarrow1,
\]
a contradiction. The set $D\cap\{F_0\leq c\}$ is therefore closed and bounded, hence compact.

\textbf{Step 3. Smoothing and descent to $\C^k/\Gamma$.}\par\nopagebreak
(5) Take a nonnegative smooth radial function $\chi$ supported in the unit ball of $\C^k$ with integral one for real Lebesgue measure. Put
\[
    \varphi(z)=\int_{\C^k} F_0(z-u)\chi(u)\,du .
\]
Convolution makes $\varphi$ smooth, and averaging preserves nonnegativity and convexity. For $\gamma\in\Gamma$, the change of variables $u=A_\gamma v$ preserves the measure and the radial kernel, so
\[
    \varphi(\gamma z)=\int_{\C^k} F_0(\gamma(z-v))\chi(v)\,dv=\varphi(z).
\]
By (3), $|\varphi(z)-F_0(z)|\leq\int_{\C^k}|u|\chi(u)\,du\leq1$. Hence
\begin{equation}\label{eq:compact-representatives}
    D_c:=D\cap\{\varphi\leq c\}\subseteq D\cap\{F_0\leq c+1\}
\end{equation}
is compact since it is closed in the compact set on the right.

(6) The map $q_k$ is a local biholomorphism by Theorem~\ref{A}(2). Thus the induced function on $\C^k/\Gamma$ is smooth, and its sublevel set at height $c$ equals $q_k(D_c)$ by (1) and invariance. This proves Theorem~\ref{B}(1). Also, for $\xi\in\C^k$ viewed as a real vector, convexity gives
\[
    4\left.\frac{\partial^2}{\partial\zeta\,\partial\bar\zeta}
       \varphi(z+\zeta\xi)\right|_{\zeta=0}
    =D^2\varphi_z(\xi,\xi)+D^2\varphi_z(J\xi,J\xi)\geq0 ,
\]
where $D^2$ denotes the real Hessian in linear coordinates. Thus $\varphi$ is plurisubharmonic. For $k=0$ the same conclusions hold with $D_c=D\cap\{\varphi\leq c\}$, which is a point or empty.

\subsubsection{Averaging on the nonflat factor and descent to the two quotients}

\kh\par\nopagebreak
\textbf{Step 4. A strictly plurisubharmonic exhaustion when $r>0$.}\par\nopagebreak
(7) If $r=0$, take $\psi=0$. For $r>0$ we average a strictly plurisubharmonic exhaustion over a compact group of holomorphic automorphisms, as in \cite{Akhiezer82}. See also \cite{HeinznerHuckleberry94} for invariant exhaustions on Stein manifolds. Let $\nu$ be the normalized Haar measure of the compact group $\mathcal I_r$ in Proposition~\ref{prop:compact-groups}. With $H(w)=|w|^2$ in the global holomorphic coordinates on $\C^r$, define
\[
    \psi(w)=\int_{\mathcal I_r} H(f(w))\,d\nu(f).
\]
This function is nonnegative and invariant under $\mathcal I_r$ by right invariance of $\nu$. The Riemannian isometry group is a Lie group acting smoothly by the Myers--Steenrod theorem \cite{MyersSteenrod39}. Thus $\mathcal I_r$ acts smoothly as a closed subgroup. On the product of $\mathcal I_r$ with any compact coordinate ball, all derivatives of the integrand in $w$ are bounded. Hence $\psi$ is smooth and
\[
    \sq\partial\bpartial\psi
    =\int_{\mathcal I_r}f^*(\sq\partial\bpartial H)\,d\nu(f)>0
\]
since every $f$ is biholomorphic and $\sq\partial\bpartial H>0$.

(8) If $\psi(w)\leq c$, compactness of $\mathcal I_r$ gives an $f$ with $H(f(w))=\min_{b\in\mathcal I_r}H(b(w))\leq c$. Hence
\[
    \{\psi\leq c\}\subseteq\{f^{-1}(x):f\in\mathcal I_r,\ H(x)\leq c\}.
\]
The right-hand side is compact as a continuous image of $\mathcal I_r\times\{H\leq c\}$. The left-hand side is closed, hence compact. This proves Theorem~\ref{B}(2).

On the complementary factor $Y=\C^r\times K$, put $\widetilde\psi(w,\kappa)=\psi(w)$. Under the isomorphism following Proposition~\ref{prop:compact-groups}, normalized Haar measure on $\mathcal I(Y,\omega_Y)$ corresponds to the product of the normalized Haar measures on $\mathcal I_r$ and $\mathcal I_K$. Since $(w,\kappa)\mapsto |w|^2$ is independent of $\kappa$, its average over the full group is precisely $\widetilde\psi$. This invariant function is smooth and plurisubharmonic as the pullback of $\psi$ by the first projection. It is an exhaustion since $\{\widetilde\psi\leq c\}=\{\psi\leq c\}\times K$ is compact for every $c\in\R$. This includes the case $r=0$, when $Y$ is compact and $\widetilde\psi=0$.

\textbf{Step 5. Exhaustion of $B$ and $M$.}\par\nopagebreak
(9) Since $f_\gamma\in\mathcal I_r$, we have
\[
    \varphi(\gamma z)+\psi(f_\gamma(w))=\varphi(z)+\psi(w).
\]
Hence \eqref{eq:psh-exhaustions} defines a smooth function $\Psi_B$ on $B$. Since $q$ is a local biholomorphism and $q^*\Psi_B$ is the sum of the pullbacks of $\varphi$ and $\psi$ by the two projections, $\sq\partial\bpartial\Psi_B\geq0$.

(10) For $c\geq0$, let $P_c=\{w\in\C^r:\psi(w)\leq c\}$, compact also when $r=0$. If $\Psi_B([z,w])\leq c$, nonnegativity gives $\varphi(z)\leq c$ and $\psi(w)\leq c$. Choose $\gamma$ with $\gamma z\in D$. Then $\gamma z\in D_c$ and the same $\gamma$ gives $f_\gamma(w)\in P_c$. Consequently
\[
    \{\Psi_B\leq c\}\subseteq q(D_c\times P_c).
\]
The sublevel set is closed in $B$ and the right-hand side is compact. For $c<0$ the sublevel set is empty. Thus $\Psi_B$ is an exhaustion.

(11) Finally, $\Psi_M=\Psi_B\circ p$ is smooth and plurisubharmonic by holomorphicity of $p$. For every $c\in\R$, the set $\{\Psi_M\leq c\}=p^{-1}(\{\Psi_B\leq c\})$ is compact by properness of $p$. This proves Theorem~\ref{B}(3).\hfill$\square$

\kh

\begin{proof}[Proof of Corollary~\ref{cor:weakly-pseudoconvex}]
Apply Theorem~\ref{B} to the splitting and actions supplied by Theorem~\ref{A}. The resulting function $\Psi_M$ is a smooth plurisubharmonic exhaustion of $M$. Hence $M$ is weakly pseudoconvex.
\end{proof}

\newpage

\noindent\textbf{Declaration of AI use.} The author used ChatGPT 6.3 to  prepare this note.

\end{document}